\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1in,top=.95in,bottom=.81in,headheight=16pt,headsep=17pt,footskip=29pt]{geometry}
\makeatletter
\def\ps@lemma{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\normalfont\small
    \textit{Project Lemma}\enspace\PLnumber\hfil
    \@date\enspace$\cdot$\enspace Version~\PLversion}%
    \vskip4pt\hrule height .35pt}}%
  \def\@oddfoot{\normalfont\small\hfil\thepage\hfil}%
  \let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\renewcommand{\maketitle}{%
  \par\begingroup\centering
  {\LARGE\bfseries\@title\par}\vskip10pt
  {\large\@author\par}\endgroup\vskip5pt}
\makeatother
\newcommand{\PLsubjects}[2]{\par\begingroup\small
  \noindent\textbf{Keywords}\quad #1\par
  \noindent\textbf{Mathematics Subject Classification (2020)}\quad #2\par\endgroup}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{plain}
\newcommand{\PLreferences}{%
  \small\let\PLorigbib\thebibliography
  \renewcommand{\thebibliography}[1]{\PLorigbib{##1}%
    \setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}}}
\newcommand{\PLnumber}{039}
\newcommand{\PLversion}{1.0.0}
\hypersetup{
  pdftitle={A Sharp Height Threshold for Cubic Imbalance in Latin Rectangles},
  pdfauthor={Troy Valiyaparampil},
  pdfsubject={The range of heights admitting a uniform cubic lower bound for total absolute distance error},
  pdfkeywords={Latin rectangles, imbalance, permutations, spatial balance}}
\title{A Sharp Height Threshold for Cubic Imbalance\\in Latin Rectangles}
\author{Troy Valiyaparampil\\{\small Independent researcher}}
\date{28 December 2026}
\newtheorem{proposition}[theorem]{Proposition}
\makeatletter
\newcommand{\bincaption}[1]{\par\@makecaption{\fnum@figure}{#1}}
\makeatother
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\pr}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Lin}{\mathcal L}
\newcommand{\Prod}{\mathcal P}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\begin{document}
\maketitle
\begin{abstract}
For each pair of symbols in a Latin rectangle, add their distances
over all rows. The imbalance is the sum of the absolute deviations of
these totals from their mean. We prove that the minimum imbalance has
cubic order in the width, uniformly from height two up to a fixed
fraction of the width, exactly when that fraction is below
\(6/\pi^2\), about \(0.608\). At this threshold and at every fixed proportion above
it and below one, the minimum divided by the cube of the width has
lower limit zero for either rounding of the height. The two witnesses
share a height and their widths differ by at most one. Strictly above
the threshold both admit a power saving. At proportion \(3/4\) we obtain
subcubic imbalance by changing the ranks and repairing columns in
an earlier construction whose ranking forces at least cubic imbalance.
To prescribe heights we count how often one symbol lies between
two others, delete symbols and repair columns.
\end{abstract}
\PLsubjects{Latin rectangles, imbalance, permutations, spatial balance}{05B15, 05D40, 11T24}

\section{The range of heights}\label{sec:range}

Can a Latin rectangle give every pair of symbols nearly the same
total distance? For \(1\le k\le n\), write \(P_i(x)\) for the position
of symbol \(x\) in row \(i\) of a \(k\times n\) rectangle. Number symbols
and positions from \(0\) to \(n-1\). Thus \(P_i\) inverts the displayed row.
Each \(P_i\) is a permutation and \(P_1(x),\ldots,P_k(x)\) are
distinct for every \(x\). Following Li and Ganesh~\cite{LiGanesh}, put
\begin{equation}\label{eq:score}
 I(P)=\sum_{x<y}\left|
  \sum_{i=1}^k |P_i(x)-P_i(y)|-\frac{k(n+1)}3\right|,
 \qquad A(k,n)=\min_P I(P).
\end{equation}
Each distance \(j\) occurs \(n-j\) times per row. Hence the expression
inside the outer absolute value has sum zero over pairs.
If \(k\) grows proportionally to \(n\), achieving \(I=o(n^3)\) means
that the average absolute error in a pair's \emph{total} distance is
\(o(n)\), even though the target total has order \(n^2\).

\begin{theorem}[Uniform threshold]\label{th:cutoff}
Let \(\tau=6/\pi^2\) and \(a>0\). There are constants \(c_a,C_a>0\)
such that for all sufficiently large \(n\) and every
\(2\le k\le\min(n,an)\),
\[
             c_a n^3\le A(k,n)\le C_a n^3
\]
if and only if \(a<\tau\). The same equivalence holds for the lower
bound alone. There are Latin rectangles with \(k,n\to\infty\),
\(k/n<\tau\), \(k/n\to\tau\) and \(I(P)/n^3\to0\).
\end{theorem}

The witnesses in Theorem~\ref{th:cutoff} may leave a gap of many
rows below the prescribed height \(\lfloor\tau n\rfloor\).
Even a gap of one row is significant.
If a row is deleted, the sum of the imbalances before and after
deletion is at least the one-row norm~\cite[Proposition 6]{Ferudun},
\[
 \sum_{j=1}^{n-1}(n-j)|j-(n+1)/3|
       = (8/81+o(1))n^3
\]
by the triangle inequality in~\eqref{eq:score} and integration of
\((1-t)|t-1/3|\) on \([0,1]\).

We keep the height fixed and change the width. For \(0<a<1\) set
\[
 L_-(a)=\liminf_{n\to\infty}\frac{A(\lfloor an\rfloor,n)}{n^3},
 \qquad
 L_+(a)=\liminf_{n\to\infty}\frac{A(\lceil an\rceil,n)}{n^3}.
\]
Write \(x_+=\max(x,0)\).

\begin{theorem}[Prescribed heights]\label{th:round}
For \(0<a<1\) both lower limits are at least \((\tau-a)_+/12\).
For \(1/2\le a<1\) both are at most \(\frac23(\tau-a)_+\).
Thus each vanishes exactly for \(\tau\le a<1\).

For every fixed \(\tau\le a<1\) there are common heights \(k_j\)
and two widths
\begin{equation}\label{eq:two}
 t_j=\lfloor k_j/a\rfloor,\qquad s_j=\lceil k_j/a\rceil,\qquad
 2\le k_j<t_j\le s_j\le t_j+1,\quad s_j<k_{j+1},
\end{equation}
with \(\lfloor a s_j\rfloor=k_j=\lceil a t_j\rceil\).
Both ratios of height to width tend to \(a\). For each \(j\ge1\)
and \(n\in\{t_j,s_j\}\) there is a \(k_j\times n\) Latin
rectangle \(P\) with \(I(P)/n^3\le1/j\).
If \(a>\tau\), we can also require
\begin{equation}\label{eq:power}
 n\left(I(P)/n^3\right)^{256}\le K(a)
\end{equation}
with a single \(K(a)>0\) for both sequences.
\end{theorem}

Bound~\eqref{eq:power} gives \(I(P)=O_a(n^{3-1/256})\) on these
subsequences. The widths need not coincide. At \(a=\tau\), for
example, \(k=3\) gives \(t=4\), \(s=5\). Then
\(\lceil4\tau\rceil=\lfloor5\tau\rfloor=3\), whereas
\(\lfloor4\tau\rfloor=2\) and \(\lceil5\tau\rceil=4\).
This illustrates the rounding, independently of the size of the score.

The lower limit over the whole range is
\[
 R(a)=\liminf_{n\to\infty}
   \min_{2\le k\le\min(n,an)}\frac{A(k,n)}{n^3}\qquad(a>0).
\]
For \(1/2\le a<1\) the floor height is eventually admissible, so
\[
 \frac{(\tau-a)_+}{12}\le R(a)\le L_-(a)\le\frac23(\tau-a)_+,
\]
where the first inequality follows from the cosine estimate in
Section~\ref{sec:select}. In particular the loss of the uniform
lower bound is linear as \(a\) increases to \(\tau\).
A shorter proof of the threshold, using fixed moduli and no deletion,
will first give
\begin{equation}\label{eq:range}
 \frac{\tau-a}{12}\le R(a)\le\frac{5}{3a}(\tau-a)
 \quad(1/2\le a\le\tau),\qquad R(a)=0\quad(a\ge\tau).
\end{equation}

For rational proportions above the threshold one can fix an
arithmetic family of dimensions without any rounding.

\begin{theorem}[Prescribed rational proportions]\label{th:ray}
Let \(0<u<v\) be integers with \(\tau<u/v\). Write
\begin{equation}\label{eq:jordan}
 B(m)=m^2\prod_{\ell\mid m,\ \ell\ {\rm prime}}(1-\ell^{-2}).
\end{equation}
There are arbitrarily large choices of \(m\), divisible by \(u^2\),
and integers \(B(m)<C<m^2\) with \(B(m)v=Cu\). For each such choice,
as \(p\) runs through the odd primes,
\[
 k=B(m)(p-1)/2,\qquad n=C(p-1)/2,\qquad A(k,n)/n^3\longrightarrow0.
\]
In particular \(k=\lfloor un/v\rfloor=\lceil un/v\rceil\) exactly.
\end{theorem}

Here \(m,C\) are fixed before any tolerance on the score is specified.
Proposition~\ref{prop:fixed} also allows \(C=m^2\). Thus \(m=6\),
\(C=36\) gives \(k=12(p-1), n=18(p-1)\) at proportion \(2/3\).
The results do not prescribe a construction at every width.

These widths illustrate how much the answer can change with height.
At \(n=18(p-1)\), the normalized minimum stays bounded away from
zero at \(k=\lfloor3n/5\rfloor\), tends to zero at \(k=2n/3\),
then stays bounded away from zero again at \(k=n-1\).
The first assertion follows from Theorem~\ref{th:cutoff}, since
\(3/5<\tau\). The last uses Ferudun's lower bound
\(A(n-1,n)\ge(1/(18\sqrt3)-o(1))n^3\)~\cite[Theorem 4]{Ferudun}.
The minimizers at these heights may be different.

\section{Related work}

D\'iaz, Le Bras and Gomes~\cite{diaz} studied exact balance. Li and
Ganesh~\cite[Remark 8 and Section 10]{LiGanesh} ask how imbalance
changes as the height grows towards the width, and distinguish this
from the existence of perfectly balanced rectangles.
The signed lower bound in~\cite{PL010} concerns the former question.
Ma and Zhang~\cite[Theorem 1]{MaZhang} use cosine weights to obtain
the threshold coefficient for the dimension of a perfectly balanced
rectangle. The cut identity used with these weights also appears
in~\cite{trureturing}. Abdul-Hadi~\cite{AHsmall} gives a cosine
inequality for general imbalance. Theorem~1 of~\cite{PL036} proves
uniform cubic order below \(\tau\). Proposition~4 there gives a cubic
upper bound for every fixed \(0<a<1\). We show that the uniform cubic
lower bound fails for every \(a\ge\tau\).

In design terminology a symbol gives a point, with one coordinate per
row. The modified Williams transformation of Wang, Xiao and
Xu~\cite[Section 2.3]{WangXiaoXu} and the maximin designs of Yuan,
Yin, Xu and Liu~\cite{Yuan} concern minimum \(L_1\) distance.
A relative estimate on that minimum can allow a shortfall of order
\(n\) on many pairs, which matters in~\eqref{eq:score}.

The closest construction is Abdul-Hadi's torus
model~\cite[Sections 4--5]{AHtorus}. It already uses primitive
directions, the fold below and the Euler product giving \(\tau\).
Within a block family it gives the sharp infimum \(\tau\) for
proportions allowing maximum distance error \(o(n^2)\).
Abdul-Hadi also computes a cubic lower bound on the sum of the
absolute errors in that construction. The following comparison shows
where the two criteria part company.

\section{Two rankings of the same numbers}\label{sec:comparison}

Let \(f(t)=2\dist(t,\Z)\), a triangle wave taking values in \([0,1]\).
Fix a prime \(p\ge5\), write \(d=p-1\), and take \(T\subset\F_p^*\)
containing one member of each pair \(\{x,-x\}\). Fractions \(s/p\)
for \(s\in\F_p\) are read modulo one. The same convention applies to
residues modulo other integers.

\subsection{A common starting array at height three quarters}

In \((\Z/6\Z)^2\), omit the four vectors \(a\) with \(2a=0\).
Choose representatives \(a_i\) of the remaining \(16\) opposite pairs.
Choose \(w_j\) from the \(12\) opposite pairs of primitive vectors,
those whose two coordinates together with \(6\) have gcd one.
Put \(c=16\). Use \(n=cd\) symbols \((i,r)\) and \(k=12d\)
orderings \((j,y)\), with \(r,y\in\F_p^*\).
Abdul-Hadi's ideal entries~\cite[Section 5]{AHtorus}, divided by
\(cp\), are
\begin{equation}\label{eq:old}
 f\big(ry/p+\det(a_i,w_j)/6\big).
\end{equation}
We regard his orderings as our rows. In his integer array the
positions for the \(i\)th group in a given row have the form
\(cQ_{ij}(ry)+\lambda_{ij}\), with \(Q_{ij}\) a bijection onto
\(\{0,\ldots,d-1\}\) and \(\lambda_{ij}\) fixed within the group.
Thus every group occupies an arithmetic progression of step \(c\).

Here is the obstruction calculated in~\cite{AHtorus}. The sum of
the signed deviations on pairs in the same group is
\[
 k c^2\frac{d^3-d}{6}
       -c\binom d2\frac{k(n+1)}3
       =\frac{kn(n-c)(c-1)}{6c}.
\]
The cross-group sum is its negative. Consequently
\begin{equation}\label{eq:oldcost}
 \frac{I}{n^3}\ge \frac{15}{64}\left(1-\frac1{p-1}\right).
\end{equation}
This holds for every choice of the bijections in that rule.

Now write \(r=\sigma x,\ y=\delta l\) with \(x,l\in T\) and
\(\sigma,\delta\in\{1,-1\}\). Change the indices by
\[
 (i,r)\longmapsto(\sigma a_i,x),\qquad
 (j,y)\longmapsto\big(\delta(w_{j,2},-w_{j,1}),l\big).
\]
These are bijections. By evenness of \(f\), the entry in~\eqref{eq:old}
is exactly \(f(lx/p+\sigma\delta\det(a_i,w_j)/6)\).
For instance, take \(p=5,\ T=\{1,2\},\ a_i=(1,0),\
w_j=(0,1),\ r=-2,\ y=1\). Both expressions give \(7/15\).
Dropping the sign on \(a_i\) would give \(13/15\). At this prime
the dimensions are \(48\) by \(64\), and~\eqref{eq:oldcost} forces
\(I\ge46080\) for the progression ranking. Our improvement is
asymptotic.

The new array will use these same real numbers. It changes the
relative ranks of the groups and then repairs the columns.
Proposition~\ref{prop:fixed} below, with \(B=24\) and \(C=32\),
gives \(I/n^3\to0\) at these very dimensions. The identification
above uses the omission of the four self-opposite vectors. For
\(2a=0\), the two old labels with \(r\) and \(-r\) would have
identical ideal entries. Our construction can include such a vector
once for each \(x\in T\).

\subsection{The construction at a fixed modulus}

For an integer \(m\ge2\), let \(H=(\Z/m\Z)^2\) and
\(L=\{b\in H:\gcd(b_1,b_2,m)=1\}\). Inclusion-exclusion gives
\(|L|=B=B(m)\) as in~\eqref{eq:jordan}.
A class is an element of a set \(E\) of size \(C>B\), with an
involution \(\iota\) and a map \(z:E\to H\) satisfying
\(z(\iota e)=-z(e)\). Use symbols \((e,x)\in E\times T\)
and rows \((b,l)\in L\times T\). The dimensions are
\[
               n=Cd/2,\qquad k=Bd/2.
\]
The real entry for this symbol and row is
\begin{equation}\label{eq:raw}
 u_{be}(lx),\qquad
 u_{be}(s)=f(s/p+\theta_{be}),\qquad
 \theta_{be}=b\cdot z(e)/m .
\end{equation}
For \(e=\sigma a_i\) and \(b=\delta(w_{j,2},-w_{j,1})\)
this recovers the preceding example.

\begin{proposition}[Fixed modulus]\label{prop:fixed}
Use either of the following sets of classes, with negation within
each copy and \(z\) forgetting the copy.
\begin{enumerate}
\item A subset of \(H\) closed under negation, of size \(C>B\).
Set \(D=0\).
\item All of \(H\), together with a second copy of a subset closed
under negation, of size \(0\le D\le m^2\). Thus \(C=m^2+D\).
\end{enumerate}
For each fixed choice, the indicated dimensions satisfy
\begin{equation}\label{eq:copy}
 \limsup_{\substack{p\to\infty\\p\ {\rm prime}}}
      \frac{A(Bd/2,Cd/2)}{(Cd/2)^3}
             \le \frac{5BD}{3C^2}.
\end{equation}
\end{proposition}

Every requested subset size occurs. Order the two-element orbits
of negation first. Up to their combined size we can use whole pairs
and, for odd size, the singleton zero. Beyond that size include all
pairs and as many fixed points as needed.

\paragraph{Why an adjustment of ranks is needed.}
In units of \(n\), the target distance per row is
\[
                 q_n=\frac{n+1}{3n}=\frac13+\frac{2}{3Cd}.
\]
A systematic error of size \(1/d\) per row in these units can
produce cubic imbalance. In Section~\ref{sec:raw} we calculate the
error from using two symbols in a common row. Section~\ref{sec:calibrate}
chooses a random change of scale for the classes to compensate for
it. Sections~\ref{sec:lines} and~\ref{sec:sum} bound the remaining
error \emph{in absolute value} over pairs. Section~\ref{sec:repair}
turns the resulting rows into a Latin rectangle. For the first
proof we fix \(m,E,\iota,z\) and allow constants to depend on them.
Section~\ref{sec:growing} makes the dependence explicit for the
prescribed-height problem.

\section{The error from a common row}\label{sec:raw}

Fix \(e,e'\) and a direction \(b\). Abbreviate \(u=u_{be}\),
\(v=u_{be'}\), and let \(D_*(s,t)=|u(s)-v(t)|\). For functions on
\((\F_p^*)^2\) write
\[
 \Lin_r F=\frac1d\sum_{s\ne0}F(s,rs),\qquad
 \Prod F=\frac1{d^2}\sum_{s,t\ne0}F(s,t).
\]
The slope for a pair with indices \(x,y\in T\) is \(r=y/x\).
If \(x\ne y\), it belongs to \(\mathcal R=\F_p^*\setminus\{1,-1\}\).
An average over directions means the uniform average on \(L\).

\begin{lemma}\label{lem:raw}
For \(r\in\mathcal R\), uniformly in \(r\),
\begin{equation}\label{eq:rawdiff}
 \E_b(\Lin_r-\Prod)D_*=
 \frac{\ind_{z(e)=z(e')}+\ind_{z(e)=-z(e')}}{3d}+O(d^{-2}).
\end{equation}
At slope \(1\),
\(\E_b\Lin_1 D_*=(1-\ind_{z(e)=z(e')})/3+O(1/d)\).
\end{lemma}

\begin{proof}
The periodic polynomial \(\beta(t)=\{t\}^2-\{t\}+1/6\) satisfies
\begin{align}
 |f(x)-f(y)|&=\tfrac13-2\beta(x-y)-2\beta(x+y)
                            +\beta(2x)+\beta(2y),\label{eq:triangle}\\[4pt]
 \sum_{j=0}^{h-1}\beta(t+j/h)&=\beta(ht)/h
                              \qquad(h\ge1).\label{eq:bern}
\end{align}
For the first identity reduce by symmetry to \(0\le y\le x\le1/2\)
and expand. For the second, reduce \(t\) modulo \(1/h\) and sum
the quadratic. In particular
\begin{equation}\label{eq:prim}
          \E_{b\in L}\beta(b\cdot a/m)=\ind_{a=0}/6
                     \qquad(a\in H).
\end{equation}
Indeed, for \(h\mid m\), summing over both coordinates of \(b\)
divisible by \(m/h\) gives \(g^2/6\), where \(g=\gcd(a_1,a_2,h)\).
The dot product modulo \(h\) has \(h/g\) equally frequent values,
so this follows from~\eqref{eq:bern}. Inclusion-exclusion over the
primes of \(m\) now gives, before division by \(6B\), the product
over \(\ell^j\Vert m\) of
\(\gcd(a_1,a_2,\ell^j)^2-\gcd(a_1,a_2,\ell^{j-1})^2\).
It vanishes unless \(a=0\), when it equals \(B\).

On the whole field, all four arguments of \(\beta\)
in~\eqref{eq:triangle} vary uniformly on a translated grid of size
\(p\), both on a line of slope \(r\in\mathcal R\) and on the square.
Both full means are therefore \(1/3+O(p^{-2})\).
For \(r=1\) the difference argument is constant, giving the second
claim by~\eqref{eq:prim} after deleting \(s=0\).

Put \(v_0=u(0),\ w_0=v(0)\) and
\(\ell(t)=\int_0^1|t-x|\,dx=t^2-t+1/2\).
Deleting the origin on the line and the two axes on the square gives
\begin{align*}
 \Lin_rD_* &=\tfrac13+\big(\tfrac13-|v_0-w_0|\big)/d+O(d^{-2}),\\
 \Prod D_* &=\tfrac13+\big(\tfrac23-\ell(v_0)-\ell(w_0)\big)/d
                       +O(d^{-2}).
\end{align*}
Each full axis mean equals the corresponding integral up to \(O(1/p)\)
by the Lipschitz bound and the uniform distribution of \(f\) on a
period. Since \(\ell(f(t))=1/3+\beta(2t)\), the two one-variable
terms cancel on subtraction. Apply~\eqref{eq:triangle}
and~\eqref{eq:prim} to the remaining terms.
\end{proof}

\section{Choosing one distribution for a whole row}\label{sec:calibrate}

We want the independent-residue mean \(\Prod\) to remove the
first-order term in~\eqref{eq:rawdiff}, except for the target
increment \(2/(3Cd)\). This calls for a change of size \(d^{-1/2}\)
in the class distributions. Its quadratic contribution has the
right size. The main issue is to make the linear contribution small
enough even \emph{after} ranking finitely many keys.

\subsection{A family of keys}\label{sec:keys}

Let \(V\subset\R^E\) consist of vectors invariant under \(\iota\)
whose coordinates sum to zero. Its orthogonal projection is
\[
        \Pi_{ee'}=\tfrac12(\ind_{e=e'}+\ind_{e=\iota e'})-1/C.
\]
To see why this is the relevant matrix, suppose first that \(z\) is
injective. The main term in~\eqref{eq:rawdiff} then equals
\[
             \frac{2}{3Cd}+\frac{2\Pi_{ee'}}{3d}.
\]
The first summand is just the increment needed in \(q_n\).
We must subtract the second. With repeated images we use the same
matrix on classes and count the unmatched terms separately.

Choose a piecewise linear vector \(G(t)\in V\), vanishing
at \(0,1\), such that
\begin{equation}\label{eq:gram}
 \int_0^1 (1-2t)G_e(t)\,dt=0,\qquad
 \int_0^1 G_e(t)G_{e'}(t)\,dt=\Pi_{ee'}/3 .
\end{equation}
For an explicit choice let \(J=\lceil\sqrt C\rceil\).
Assign successive intervals of length \(1/(2J^2)\) in the first
half of \([0,1]\) to the classes. In each coordinate use a tent
zero off its interval in that half, linear from zero at the ends to
height \(J\) at the midpoint. Reflect about \(1/2\).
These functions have disjoint interiors of support and each has
squared integral norm \(1/3\). Apply \(\Pi\) to this vector of
functions. Reflection and \(\Pi\Pi^\top=\Pi\)
give~\eqref{eq:gram}.

Write \(\epsilon=1/\lceil\sqrt d\rceil\). Let \(H_0\) interpolate
linearly the values \(0,4,0,-4,0\) at successive quarter points of
\([0,1]\), so \(\int_0^1(1-2t)H_0(t)\,dt=1\). For \(h\in V\) put
\begin{equation}\label{eq:key}
 F_{e,h}(t)=t+\epsilon G_e(t)+d^{-1}h_eH_0(t),\qquad
 K_{be,h}(s)=F_{e,h}^{-1}(u_{be}(s)).
\end{equation}
For any fixed bound on \(h\) and all sufficiently large \(p\), the
slopes of \(F_{e,h}\) lie in \([1/2,2]\). These distribution
functions average to \(t\) over the classes. In row \((b,l)\) we
sort all symbols \((e,x)\) by increasing \(K_{be,h}(lx)\).
The \emph{same} \(h\) is used for every symbol of that row.

\subsection{Midranks and the rounding error}

Normalize position \(i\) to \((i+1/2)/n\). For a fixed \(b,h\),
pool all \(Cd\) keys with \(e\in E,\ s\in\F_p^*\). Define
\(M_{be,h}(s)\) to be the number of keys strictly below its key
plus half the number equal, divided by \(Cd\).
The involution \((e,s)\mapsto(\iota e,-s)\) preserves keys, and
exactly one member of each such pair has its field index in \(lT\).
Thus the actual row has half of each multiplicity. Within a tie
use a fixed order or its reverse with equal probability. The expected
normalized positions are exactly the midranks. Changing signs gives
\begin{equation}\label{eq:sym}
 M_{-b,e,h}(s)=M_{b,e,h}(-s)=M_{b,\iota e,h}(s).
\end{equation}

Let \(W_{be,h}\) be the empirical distribution function of the \(d\)
midranks for class \(e\). We use the following two estimates.
\begin{align}
 \norm{W_{be,h}-F_{e,h}}_\infty&\le 14/d,\label{eq:w}\\
 M_{be,h}(s)&=u_{be}(s)-\epsilon G_e(u_{be}(s))+O(1/d).
                                                     \label{eq:mid}
\end{align}
Indeed, a sublevel set of the fold is a circular interval.
Counting a translated \(p\)-grid in it, then omitting the origin,
gives distribution error at most \(4/d\) from uniform. The same
bound holds for keys relative to \(F_{e,h}\) by monotonicity.
Averaging over \(e\), the pooled key distribution is within \(4/d\)
of the identity. There are at most two preimages of a fold value
per class, so a tie has size at most \(2C\). Passing from the upper
rank to the midpoint costs at most \(1/d\). Thus
\(\abs{M_{be,h}(s)-K_{be,h}(s)}\le5/d\).
The slope bound gives~\eqref{eq:w} with \(4+2\cdot5=14\).
Since \(K_{be,h}(s)=u_{be}(s)+O(\epsilon)\), substitution
in~\eqref{eq:key} and the Lipschitz bound on \(G\)
give~\eqref{eq:mid}. In~\eqref{eq:w} the constant is independent
of the chosen bound on \(h\). Only the required size of \(p\) changes.

\begin{lemma}[Common choice of weights]\label{lem:law}
There is a probability distribution on the fixed list
\(h=\pm15C\Pi\mathbf e_i\), where \(\mathbf e_i\) are coordinate
vectors, such that, for all pairs of classes,
\begin{equation}\label{eq:product}
 \E_{b,h}\Prod D_h=\frac13-\frac{2\Pi_{ee'}}{3d}+O(d^{-3/2}),
 \qquad D_h(s,t)=|M_{be,h}(s)-M_{be',h}(t)|.
\end{equation}
The weights can depend on \(p\). The choices of \(b\) and \(h\) are
independent.
\end{lemma}

\begin{proof}
The possible linear error after ranking is measured by
\[
 \gamma_e(h)=\E_b\int_0^1(1-2t)(W_{be,h}(t)-t)\,dt .
\]
It is invariant under \(\iota\) by~\eqref{eq:sym}.
Equations~\eqref{eq:gram}, \eqref{eq:key} and~\eqref{eq:w} give
\(\norm{d\gamma(h)-h}_\infty\le14\). In addition,
\begin{equation}\label{eq:const}
       \left|\frac1C\sum_e\gamma_e(h)\right|\le 1/(3d^2).
\end{equation}
Indeed the integral defining each coordinate is the mean of
\(\ell(M)-1/3\) over that class, before averaging over \(b\).
In the full pool a tie of size \(s\) represents an interval of
length \(s/(Cd)\) by its midpoint. Since \(\ell\) is quadratic with
leading coefficient one, the error of this midpoint rule on that
interval is \(-s^3/(12(Cd)^3)\). Now use \(s\le2C\) and sum the
lengths.

For every unit vector \(v\in V\), a largest coordinate in absolute
value gives an \(h\) from the list with
\(\langle v,h\rangle\ge15\sqrt C\). Then
\(\langle v,\Pi d\gamma(h)\rangle\ge\sqrt C\).
Hence zero belongs to the convex hull of the projected vectors.
Otherwise the direction opposite to a closest point would violate
this inequality. Take weights giving zero, or just \(h=0\)
when \(V=\{0\}\). By~\eqref{eq:const},
\(\E_h\gamma_e(h)=O(d^{-2})\) for every \(e\).
The prescription is finite. Midranks are rational, and the constraints
on the weights can be solved over the rationals by taking a minimal
affinely independent support.

For two independent draws on \([0,1]\) with distribution functions
\(W,W'\), the expected absolute distance is the integral of
\(W+W'-2WW'\), by cutting between the draws. Put \(A=W-t\),
\(A'=W'-t\). The integral is
\[
 \frac13+\int_0^1(1-2t)(A+A')\,dt-2\int_0^1 AA'\,dt .
\]
Apply this conditional on the \emph{common} \(b,h\), with independent
field residues. The averaged linear term is \(O(d^{-2})\) as just
proved. Since \(A=\epsilon G_e+O(1/d)\), the last term is
\(-2\epsilon^2\Pi_{ee'}/3+O(d^{-3/2})\) by~\eqref{eq:gram}.
Use \(\epsilon^2=1/d+O(d^{-3/2})\).
\end{proof}

\section{From independent residues to pairs in the same row}
\label{sec:lines}

Line averages can differ markedly from square averages at individual
slopes. We need a bound on the \emph{average absolute difference}
for the change caused by ranking. The order of these operations
matters because~\eqref{eq:score} takes an absolute value for each pair.

\begin{lemma}\label{lem:disc}
For every choice of \(e,e',b,h\) above,
\begin{equation}\label{eq:disc}
 \E_{r\in\mathcal R}
   \abs{(\Lin_r-\Prod)(D_h-D_*)}
      =O\big(p^{-3/2}\log^3 p\big)=o(1/d).
\end{equation}
\end{lemma}

\begin{proof}
For \(g\) on the whole square \(\F_p^2\), set
\[
 \widehat g(i,j)=p^{-2}\sum_{s,t} g(s,t)
             \exp(-2\pi\mathrm i(is+jt)/p),\qquad
 \mathcal A(g)=\sum_{i,j}|\widehat g(i,j)|.
\]
Use the analogous convention in one variable. Write \(\Delta_r g\)
for its mean over \((s,rs)\), \(s\in\F_p\), minus its mean on
the square. Put \(q=p-3\). We use
\begin{align}
 \E_{r\in\mathcal R}|\Delta_r g|&\le\mathcal A(g)/q,\label{eq:mode}\\
 \E_{r\in\mathcal R}|\Delta_r(\xi(s)g)|&
       \le\norm{\xi}_\infty\mathcal A(g)/\sqrt q .\label{eq:weight}
\end{align}
For~\eqref{eq:mode} expand in characters. The constant cancels, and
each other frequency can have \(i+rj=0\) at most once.
For~\eqref{eq:weight} frequencies with \(j=0\) give no difference.
For \(j\ne0\) the contribution of the weighted character is
\(\widehat\xi(-i-rj)\). The indices are distinct. Apply
Cauchy--Schwarz and Parseval, then sum with weights
\(\abs{\widehat g(i,j)}\). Inverting \(r\) gives the same estimate
for a weight \(\xi(t)\).

\paragraph{Signs of translated differences.}
The Fourier norm \(\mathcal A\) is submultiplicative by convolution,
and composition with a linear form cannot increase it, by expanding
in characters. Interval indicators on \(\F_p\) have norm
\(O(\log p)\). Indeed the geometric sum at frequency \(j\ne0\) is
bounded after normalization by \(1/(2\min(j,p-j))\) for
\(1\le j<p\). A function of bounded variation along
\(0,\ldots,p-1\) is its initial value plus a sum of successive
increments times suffix indicators. Its norm is therefore at most
a constant times \(\log p\) times the sum of its supremum norm and
variation.

Let \(U=u(s)-v(t)\). For every real \(\lambda\),
\begin{equation}\label{eq:sign}
       \mathcal A(\sgn(U+\lambda))=O(\log^2 p),
                   \qquad \sgn(0)=0.
\end{equation}
To see this write \(U=f(X+Y)-f(X-Y)\), with
\[
 X=\frac{(s+t)/2}{p}+\frac{\theta_{be}+\theta_{be'}}2,\qquad
 Y=\frac{(s-t)/2}{p}+\frac{\theta_{be}-\theta_{be'}}2 .
\]
The field halves are taken in \(\F_p\) \emph{before} lifting to
fractions, and the phase halves use fixed real representatives.
For \(X,Y\in[0,1/2]\) the difference is
\(4\min(X,Y,1/2-X,1/2-Y)\). Negating either argument reverses
its sign. Hence for \(0\le a<1\) the condition \(U>a\) says that
\(X,Y\) both lie in \((a/4,1/2-a/4)\) modulo one, or both in its
negative. For \(U<-a\) use opposite intervals. For \(a\ge1\)
both tests are empty. On the finite grid weak tests are obtained
by complements or limits of strict tests. Each interval is pulled
back along a linear form with a translation. This proves~\eqref{eq:sign},
including grid ties.

\paragraph{The change of distance.}
Write the two errors in~\eqref{eq:mid} as \(\xi(s),\xi'(t)\),
each \(O(1/d)\), extending just these errors by zero at zero.
Use~\eqref{eq:mid} with these extensions to define the midranks
on the axes for this proof only. Set
\[
 c(s)=\epsilon\big(G_{e'}(u(s))-G_e(u(s))\big),\qquad
 Z=\epsilon\big(G_{e'}(v(t))-G_{e'}(u(s))\big)+\xi(s)-\xi'(t).
\]
Thus \(D_h-D_* =|U+c(s)+Z|-|U|\). Replace this by
\begin{equation}\label{eq:model}
        |U+c(s)|-|U|+\sgn(U)Z .
\end{equation}
The error vanishes for \(|U|>K\epsilon\) for a fixed sufficiently
large \(K\), since neither displacement can change the sign there.
On the remaining band the error is at most \(2|Z|=O(\epsilon^2)\)
by the Lipschitz bound. The band occupies \(O(\epsilon)\) of the
square by counting \(t\) at each \(s\). The average of its line
densities is also \(O(\epsilon)\). Indeed off \(s=0\) each point
is on at most one such line, and the origin costs at most \(1/p\).
The mean absolute discrepancy of the error is \(O(\epsilon^3)\).

The first difference in~\eqref{eq:model} equals
\(\int_0^{c(s)}\sgn(U+\lambda)\,d\lambda\), with oriented limits.
It can be written as
\[
 \int_0^{c(0)}\sgn(U+\lambda)\,d\lambda
 +\sum_{j=1}^{p-1}\ind_{s\ge j}
       \int_{c(j-1)}^{c(j)}\sgn(U+\lambda)\,d\lambda .
\]
Here \(s\ge j\) uses the standard representative. The total
variation of \(c\) and its supremum are \(O(\epsilon)\),
since the fold traverses just one period and the profiles are
Lipschitz. By~\eqref{eq:sign} and the interval bound, this expression
has Fourier norm \(O(\epsilon\log^3 p)\). The smooth terms of
\(\sgn(U)Z\) satisfy the same bound by the variation estimate.
For the arbitrary errors \(\xi,\xi'\), use~\eqref{eq:weight}
with \(g=\sgn(U)\). Together with~\eqref{eq:mode} this gives
\[
 O\left(\epsilon^3+
        \frac{\epsilon\log^3 p}{q}
        +\frac{\log^2 p}{d\sqrt q}\right)
\]
for the full-field mean absolute discrepancy.
Finally, removing the axes costs \(O(\epsilon/p)\) because
\(\norm{D_h-D_*}_\infty=O(\epsilon)\). Removing them from the
two distances separately at cost \(O(1/p)\) would lose the needed
precision.
\end{proof}

\section{Summing absolute errors and obtaining permutations}
\label{sec:sum}

For distinct symbols \(X=(e,x)\) and \(Y=(e',y)\) write
\(\mu_{XY}\) for their average normalized midrank distance,
averaging over the actual rows and the law of Lemma~\ref{lem:law}.
By~\eqref{eq:sym}, changing \(b\) to \(-b\) changes \(l\) to
\(-l\) without changing the average. We can average \(l\) over
\(\F_p^*\) instead of \(T\). Thus
\[
          \mu_{XY}=\E_{b,h}\Lin_{y/x} D_h.
\]
We will bound the normalized imbalance associated with these means,
\begin{equation}\label{eq:bill}
       J_p=\frac{k}{2n^2}\sum_{X\ne Y}|\mu_{XY}-q_n|.
\end{equation}
The sum is ordered. The factor \(1/2\) converts it to unordered
pairs, \(kn\) converts a mean normalized distance to a total in
integer units, and we divide by \(n^3\).

\paragraph{Different field indices.}
When \(x\ne y\), Lemmas~\ref{lem:raw}, \ref{lem:law}
and~\ref{lem:disc} give
\begin{align}
 \mu_{XY}-q_n
   &=\frac{\ind_{z(e)=z(e')}+\ind_{z(e)=-z(e')}
            -\ind_{e=e'}-\ind_{e=\iota e'}}{3d}
         +\rho_{ee'}(y/x),\label{eq:pair}\\
 \E_{r\in\mathcal R}|\rho_{ee'}(r)|&=o(1/d).\nonumber
\end{align}
Indeed, decompose \(\Lin_r D_h\) as
\(\Prod D_h+(\Lin_r-\Prod)D_*+(\Lin_r-\Prod)(D_h-D_*)\).
We use the same weights at every slope. The error bound is in
mean absolute value over slopes. Apply~\eqref{eq:disc} before
averaging over \(b,h\), by the triangle inequality.
For any fixed \(x\), as \(y\) ranges over \(T\setminus\{x\}\) the
slopes are distinct and number \((p-3)/2\), exactly half of
\(\mathcal R\). The mean of the absolute remainders on this subset
is at most twice that on \(\mathcal R\). Their contribution
to~\eqref{eq:bill} tends to zero.

\newpage
\begin{example}[A doubled indicator]\label{ex:double}
Take \(m=6\), all \(C=36\) classes and \(e=e'\) with \(x\ne y\).
Table~\ref{tab:two} gives the explicit main terms above \(1/3\)
in units of \(1/d\), before subtracting the target.
\par
\begin{table}[ht]
\centering
\caption{Corrections to \(1/3\) in units of \(1/d\) for two symbols
in one class at \(m=6\). The middle columns list the terms
from~\eqref{eq:rawdiff} and~\eqref{eq:product}. The last gives their sum.}
\label{tab:two}
\smallskip
\begin{tabular}{lccc}
\hline
Class & Common row & Change of ranks & Sum\\
\hline
\(e\ne -e\) & \(1/3\) & \(-2(17/36)/3\) & \(1/54\)\\
\(e=-e\)    & \(2/3\) & \(-2(35/36)/3\) & \(1/54\)\\
\hline
\end{tabular}
\end{table}
\noindent Both sums reach \(2/(3C)=1/54\). For fixed \(x\), the absolute
remainder averaged over \(y\ne x\) is \(o(1/d)\), with no such
precision required for each individual slope. Counting a fixed point
only once in the first term would leave an error of \(1/3\)
in the coefficient.
\end{example}

\paragraph{Equal field indices.}
When \(x=y\), we have \(e\ne e'\). If \(z(e)\ne z(e')\),
Lemma~\ref{lem:raw} at slope one and~\eqref{eq:mid} give error
\(O(\epsilon)\). Such pairs form at most a \(2/d\) fraction of all
ordered pairs, so their contribution to \(J_p\) is \(o(1)\).
When \(z(e)=z(e')\) use the bound one on the absolute error.

\paragraph{Cost of repeated images.}
Without copies the numerator in~\eqref{eq:pair} vanishes, and all
equal-index pairs left after excluding the diagonal have different
images. With \(D\) extra copies there are exactly \(2D\) ordered
pairs of different classes having equal images. Replacing the
second class by its involute gives another \(2D\) possible mismatches
in the opposite-image test. These sets may overlap. At most \(4D\)
ordered class pairs therefore contribute a main term for distinct
indices, each at most \(2/(3d)\) in absolute value.
For equal indices only the first \(2D\) class pairs cost a bounded
error. Since \(k/2=Bd/4\),
\begin{equation}\label{eq:budget}
 J_p\le\frac{Bd}{4}\left(
     \frac{4D}{C^2}\frac{2}{3d}+
     \frac{2D}{C^2}\frac{2}{d}\right)+o(1)
        =\frac{5BD}{3C^2}+o(1).
\end{equation}
This suffices for the fixed-modulus argument. Section~\ref{sec:growing}
will count the overlaps exactly.

\subsection{Realizing the mean by actual orders}\label{sec:orders}

Independently in each row choose \(h\) with the common weights
and break ties by the fair reversal above. Denote the resulting permutations
by \(P\). It may repeat a symbol in a column. We claim there is
an outcome with
\begin{equation}\label{eq:raworder}
                I(P)/n^3\le J_p+o(1),
\end{equation}
where~\eqref{eq:score} is used also for such lists.

For a particular row and symbol, its normalized position differs
from \(F_{e,0}^{-1}(u_{be}(lx))\) by at most \(M_0/d\) for every
outcome, where \(M_0=6+120C\).
Indeed \(\norm h_\infty\le15C\), \(\norm{H_0}_\infty=4\), and
the lower slope bound in~\eqref{eq:key} shows that the key moves
by at most \(120C/d\) upon removal of \(h\).
The midrank is within \(5/d\) of the key. A tie in an actual row
has size at most \(C\), so deviating from its center costs
at most \(C/(2n)=1/d\). Thus the possible distances
of a fixed pair in an individual row lie in an interval of bounded
length in \emph{integer} units. Independence across rows bounds
the expected absolute fluctuation of the pair total about its mean
by \(O(\sqrt{k})\), by adding variances. Summed over pairs this
costs \(O(n^2\sqrt{k})=o(n^3)\).

Conditional on \(h\), two different keys always occur in the same
relative order. For these pairs the mean integer distance equals
\(n\) times the distance of the normalized midranks. For tied pairs
the latter is zero. Each row has \(O(nC)\) tied pairs, each with
integer distance at most \(C\). Thus ties cost \(O(knC^2)\)
in all, or \(O_C(kn)\) for fixed \(C\). The triangle inequality now proves
\(\E I(P)/n^3\le J_p+o(1)\), giving~\eqref{eq:raworder}.

\subsection{Room to repair columns}\label{sec:margin}

For some fixed \(\alpha<1\) and \(K_0<\infty\), every outcome above
satisfies, for every symbol \(X\) and every interval \(J\) of integer
positions,
\begin{equation}\label{eq:interval}
         \#\{i:P_i(X)\in J\}\le\alpha |J|+K_0 .
\end{equation}
In fact, for fixed \((e,x)\), the reference keys
\(F_{e,0}^{-1}(u_{be}(lx))\) over \(b,l\) have distribution
function within \(4/d\) of \(F_{e,0}\). Average over both signs of
\(l\) using \(b\mapsto-b\), then use the same circular interval
count as in~\eqref{eq:w}. For integer endpoints \(u,v\), a position
in \(J=[u,v)\) has normalized value strictly between \(u/n\) and
\(v/n\) by the half-unit shift. Its reference key therefore lies in
\((u/n-M_0/d,v/n+M_0/d]\). The slopes of \(F_{e,0}\) are
\(1+O(\epsilon)\) and at most two. Including \(4/d\) per endpoint
for the distribution error gives the bound
\[
          \frac{B}{C}(1+O(\epsilon))|J|+B(4+2M_0).
\]
Choose \(\alpha\) strictly between \(B/C\) and one and take \(p\)
large. This is where the strict inequality \(B<C\) is used.

\section{Enforcing the column condition}\label{sec:repair}

We use the bin assignment and matching method of~\cite[Sections 5--6]{PL036}.
Here the fixed margin in~\eqref{eq:interval} lets us use narrow bins.
We include the argument because moving every entry a bounded number
of columns could already cost order \(n^3\) if one added the absolute
movements.

\begin{lemma}[Repair with a fixed margin]\label{lem:repair}
As \(n\to\infty\), let \(P\) be a list of \(k\le n\) permutations of
\(n\) symbols satisfying~\eqref{eq:interval} for fixed \(\alpha<1\).
Let \(w\) be even, with \(\log n=o(w)\) and \(w=o(\sqrt n)\).
Allow \(K_0\) to vary with \(n\), subject to \(K_0\le(1-\alpha)w/2\).
For all sufficiently large \(n\) there is a Latin rectangle \(Q\)
of the same size with
\[
 \frac{I(Q)}{n^3}\le\frac{I(P)}{n^3}+
       O\left(\frac{w^2}{n}+\frac{w}{\sqrt n}\right).
\]
For fixed \(K_0\) one can take \(w\asymp n^{1/4}\).
\end{lemma}

\begin{proof}
For large \(n\) we have \(n\ge 2w\). Split the positions into
consecutive bins of length \(w\), merging any remainder into the last
bin. Keep that last bin separate even when its length is \(w\).
Call the others ordinary. The center of a bin is the arithmetic
mean of its integer positions.

\paragraph{Assigning entries to bins.}
Across each boundary between ordinary bins, pair the positions at
distances \(a+1/2\) on either side, \(0\le a<w/2\) integral.
In each row swap the entries of a pair with probability
\begin{equation}\label{eq:swap}
                  \frac{(w-1)/2-a}{w}.
\end{equation}
The pairs are disjoint. One uniform integer in \([0,2w)\) per row,
independent across rows, suffices. Swap a pair if the integer is
less than \(w-1-2a\).
Keep only the resulting bin of each entry. Let \(C_i(X)\) be the
center assigned to the symbol originally at \(P_i(X)\).
Figure~\ref{fig:bin} shows one boundary.

\begin{figure}[ht]
\centering
\refstepcounter{figure}\label{fig:bin}%
\setlength{\unitlength}{1pt}
\begin{picture}(336,61)
\put(8,16){\framebox(160,20){}}
\put(168,16){\framebox(160,20){}}
\put(167.3,13){\rule{1.4pt}{25pt}}
\multiput(28,16)(20,0){7}{\rule{.4pt}{20pt}}
\multiput(188,16)(20,0){7}{\rule{.4pt}{20pt}}
\put(8,16){\makebox(20,20){\small0}}
\put(128,16){\makebox(20,20){\bfseries6}}
\put(148,16){\makebox(20,20){\small7}}
\put(168,16){\makebox(20,20){\small8}}
\put(188,16){\makebox(20,20){\bfseries9}}
\put(308,16){\makebox(20,20){\small15}}
\put(88,12){\rule{.4pt}{4pt}}
\put(248,12){\rule{.4pt}{4pt}}
\put(88,5){\makebox(0,0){\small \(3.5\)}}
\put(248,5){\makebox(0,0){\small \(11.5\)}}
\put(168,41){\makebox(0,0){\(\leftarrow\joinrel\relbar\joinrel\relbar\joinrel\relbar\joinrel\relbar\joinrel\relbar\joinrel\relbar\joinrel\rightarrow\)}}
\put(168,53){\makebox(0,0){\small \(5/16\)}}
\end{picture}
\bincaption{Two ordinary bins of length eight with centers \(3.5\)
and \(11.5\). Positions \(6\) and \(9\) are paired. The entry at \(6\) gets mean center
\((11/16)\cdot3.5+(5/16)\cdot11.5=6\).}
\end{figure}

Always \(|C_i(X)-P_i(X)|\le w\). For a paired entry the expected
center is exactly its original position. The centers are \(w\)
apart and the numerator in~\eqref{eq:swap} is the distance to
the original center. Only the two outer half-bins of the ordinary
chain and the separate last bin can introduce bias, affecting fewer
than \(4w\) entries per row.

\pagebreak[3]
For a bin of length \(l\), let \(g(j)\) be the probability that an
entry originally at position \(j\) goes to it. The positive superlevel
sets of \(g\) are intervals. On either side of an ordinary boundary
the probabilities increase towards the center of the chosen bin,
with value one on an unswapped outer half. For the last bin \(g\)
is its indicator. Also \(\sum_jg(j)=l\), since swaps preserve sizes.
Integrating the superlevel counts in~\eqref{eq:interval}, the expected
number of occurrences of a given symbol in this bin is at most
\[
                       \sum_i g(P_i(X))\le\alpha l+K_0 .
\]
This is at most \(\alpha'l\), where \(\alpha'=(1+\alpha)/2<1\),
by \(l\ge w\). The count is a sum of independent
indicators across rows. For \(\lambda>0\), its probability of
exceeding \(l\) is at most
\(\exp\{l[\alpha'(e^\lambda-1)-\lambda]\}\), by the exponential
moment bound \(1+x\le e^x\). Fix \(\lambda\) small enough to make
the bracket negative. Since there are at most \(n^2\) symbol-bin
pairs and \(l\ge w\), the event \(\mathcal G\) that every count
is at most its bin length has probability \(1-o(1)\), eventually at least \(1/2\).

\paragraph{Filling the bins.}
On \(\mathcal G\) make a bipartite graph for each bin, one edge
from a row to each symbol assigned to the bin in that row.
Row degrees are \(l\) and symbol degrees at most \(l\).
Add \(n-k\) dummy rows of degree \(l\) to fill the symbol deficits,
whose sum is \((n-k)l\), allowing parallel dummy edges. The regular
graph has a perfect matching by Hall's theorem, since the edges
out of any set of rows require at least as many neighbors. Removing
perfect matchings in succession colors the edges with \(l\) colors.
Discard the dummy edges and fix such a coloring for each bin.
Independently in each bin map colors to its actual columns by a
uniform bijection. The positions \(Q_i(X)\) so obtained fill every
row, and occurrences of a given symbol in a bin have different
columns. Thus \(Q\) is Latin.

\paragraph{Paying for the moves.}
For each pair \(X<Y\) let
\(\sigma_i=\sgn(P_i(X)-P_i(Y))\). Write \(\Delta_i=Q_i-P_i\).
The change in total distance equals
\begin{equation}\label{eq:signed}
           \sum_i \sigma_i\big(\Delta_i(X)-\Delta_i(Y)\big)
\end{equation}
plus twice the new distance in each row where the order reverses.
Every move has length at most \(2w\), since the bin radius is
at most \(w\). A reversal requires old distance at most \(4w\)
and gives new distance at most \(4w\). In each row at most \(4wn\)
pairs are that close. All reversal terms together cost at most
\(32knw^2\).

Split the displacement into \(C_i-P_i\) and \(Q_i-C_i\).
For the first part estimate the absolute signed sum
\emph{before conditioning} on \(\mathcal G\). Its biases cost at
most \(4knw^2\) summed over pairs, by the exceptional entries above
and at most \(n-1\) partners per entry. For each pair, the row
summands are independent and bounded by \(2w\) in absolute value,
so the expected absolute fluctuation is at most \(2w\sqrt k\).
These upper bounds still apply to the expectations of the absolute
sums multiplied by \(\ind_{\mathcal G}\), since we can drop the
indicator.

For the second part fix a successful assignment and the colorings.
For one symbol with \(t\) occurrences in a bin, its offsets from
the center are a sample without replacement from the \(l\)
centered columns. Their individual variance \(v\) is at most \(w^2\).
Two distinct offsets have covariance \(-v/(l-1)\) because all
\(l\) centered column offsets have fixed sum. A signed sum has variance at most
\(tv+t(t-1)v/(l-1)\le2tw^2\), since \(t\le l\).
The bins are independent, so the variance for the symbol over all
rows is at most \(2kw^2\). The triangle inequality for the two
symbols bounds the expected absolute contribution per pair by
\(4w\sqrt k\).

By~\eqref{eq:signed} and the triangle inequality, some successful
outcome satisfies
\[
 I(Q)\le I(P)+
       \frac{36knw^2+6w\sqrt k\binom n2}{\pr(\mathcal G)}.
\]
Indeed one can average the upper bound on the increase over the
successful outcomes, using the preceding indicator estimate.
Since \(k\le n\), division by \(n^3\) gives the asserted estimate.
\end{proof}

Applying Lemma~\ref{lem:repair} to the permutations
in~\eqref{eq:raworder} and using~\eqref{eq:budget} proves
Proposition~\ref{prop:fixed}.

\paragraph{Reproducing the construction.}
One may take \(T=\{1,\ldots,d/2\}\). For each direction and class,
compute the keys in~\eqref{eq:key} for the finite list in
Lemma~\ref{lem:law} by inverting linear pieces. The pooled midranks
then determine the weights through a rational linear system.
Choose one list element per row, sort with tie breaking and apply
the swaps, matchings and color permutations above. Alternatively,
enumerate the choices of positive probability and keep a successful
array of least imbalance. The argument guarantees existence for large
\(p\) without a bound on the efficiency of that enumeration.

\section{Selecting the heights}\label{sec:select}

We now vary the modulus. By the Euler product for the reciprocal
of \(\zeta(2)\) and the Basel identity, taking \(m\) to be successive
products of the first primes gives
\begin{equation}\label{eq:euler}
               B(m)/m^2\ \downarrow\ 6/\pi^2=\tau .
\end{equation}
This is the same arithmetic that appears in~\cite{AHtorus}.
We use subsets to prescribe a rational proportion, and extra
copies to approach \(\tau\) from below.

\begin{proof}[Proof of Theorem~\ref{th:ray}]
Multiply the successive products by \(u^2\). After all prime
divisors of \(u\) have appeared this leaves the ratios
in~\eqref{eq:euler} unchanged. Also \(u\mid B(m)\), since
\(\ell^j\Vert u\) implies \(\ell^{2j}\mid m\), and the factor
of \(B(m)\) from \(\ell^s\Vert m\) is
\(\ell^{2s-2}(\ell^2-1)\). Choose any sufficiently large such \(m\),
so \(B(m)/m^2<u/v\), and put \(C=B(m)v/u\).
Now \(B(m)<C<m^2\). Use a subset closed under negation of size \(C\)
in Proposition~\ref{prop:fixed} with \(D=0\). Nonnegativity gives
convergence to zero as claimed. All these dimensions satisfy
\(kv=nu\).
\end{proof}

\subsection{Approaching the endpoint from below}

Fix \(1/2\le a\le\tau\). For each \(m\) as in~\eqref{eq:euler}
with \(m\ge2\), put
\begin{equation}\label{eq:choose}
 C=\lfloor B(m)/a\rfloor+1,\qquad D=C-m^2 .
\end{equation}
The finite product is strictly larger than \(\tau\).
Thus \(m^2<C\le 2m^2\), the upper bound following from
\(B(m)\le m^2-1\). We have \(B(m)/C<a\). The strict inequality
is the reason for adding one even in the integral case.

\newpage
\begin{example}\label{ex:scale}
For \(m=6\), \(B=36(1-1/4)(1-1/9)=24\). Table~\ref{tab:scale}
compares three choices with \(k=12(p-1)\) rows and
\(n=C(p-1)/2\) columns.
\par
\begin{table}[ht]
\centering
\caption{Restricting or repeating classes at \(m=6\).
The last column bounds the limsup of \(A(k,n)/n^3\) over primes.}
\label{tab:scale}
\smallskip
\begin{tabular}{rllc}
\hline
\(C\) & Classes & \(k/n\) & Bound in~\eqref{eq:copy}\\
\hline
32 & omit four fixed points & \(3/4\) & \(0\)\\
36 & all vectors & \(2/3\) & \(0\)\\
40 & copy the four fixed points & \(3/5\) & \(1/10\)\\
\hline
\end{tabular}
\end{table}
\noindent In the last row~\eqref{eq:choose} uses \(a=\tau\).
Taking only \(\lfloor24/\tau\rfloor=39\) would give
\(24/39>\tau\), outside the required range. We need increasing
\(m\) to drive the bound to zero at the endpoint.
\end{example}

For each fixed \(m\), the widths indexed by primes in~\eqref{eq:copy}
give an unbounded subsequence of admissible widths. Thus
\[
 R(a)\le\frac{5B(m)D}{3C^2}
       \le\frac53\frac{D}{m^2}.
\]
Now \(D/m^2\to \tau/a-1\) by~\eqref{eq:euler}
and~\eqref{eq:choose}. This proves the upper estimate
in~\eqref{eq:range}. At \(a=\tau\) it also gives an explicit
order of choices for a sequence of witnesses. For the \(j\)th
modulus choose a prime large enough that \(k\ge j\) and the
score is less than the bound in~\eqref{eq:copy} plus \(1/j\).
Both dimensions diverge. The ratios \(B(m)/C\) converge to
\(\tau\) strictly from below, and the scores tend to zero.
No estimate uniform in the modulus is used.

\subsection{The lower bound and completion of the proofs}

For clarity we recall the cosine argument
of~\cite{MaZhang,AHsmall,PL036}. Relabel the symbols so their
positions in the first row are \(0,\ldots,n-1\), and set
\(v_j=\cos((j+1/2)\pi/n)\). The weights sum to zero and
\(\sum_jv_j^2=n/2\). For any row permutation \(P_i\),
splitting each distance into the cuts it crosses gives
\[
 -\sum_{x,y}v_xv_y|P_i(x)-P_i(y)|
      =2\sum_{s=1}^{n-1}\left(\sum_{P_i(x)<s} v_x\right)^2\ge0.
\]
For the first row the inner sum is
\(\sin(s\pi/n)/(2\sin(\pi/(2n)))\).
Its squared terms give a contribution of \mbox{\(n/[2(1-\cos(\pi/n))]\)}
to the cut formula. In the sum over all rows the constant
target on distinct pairs contributes \(nk(n+1)/6\), and the
remaining terms are bounded above by \(2I(P)\) since
\(\abs{v_j}\le1\). Consequently
\[
 I(P)\ge\frac n4\left(\frac1{1-\cos(\pi/n)}
                       -\frac{k(n+1)}3\right)
       \ge\frac{n^3}{12}\left(\tau-\frac{k}{n}\right)-\frac{nk}{12}.
\]
The last inequality uses \(1-\cos t\le t^2/2\).
Proposition~3 of~\cite{PL036} gives a stronger finite remainder.

\begin{proof}[Completion of Theorem~\ref{th:cutoff} and~\eqref{eq:range}]
For \(k\le an\) the last display gives
\(R(a)\ge(\tau-a)/12\). This proves the lower estimate
in~\eqref{eq:range} and gives a positive uniform lower coefficient
for \(a<\tau\). For the other inequality below the threshold we
use Proposition~4 of~\cite{PL036}. For integers \(q,k\ge2\)
with \(qk\le(q-1)(n-1)\) it gives
\(A(k,n)\le 2^{46}q^4 n^3\). Take \(q=4\), which works for
\(k\le\tau n\) and \(n\ge9\) since \(\tau<2/3\).
At \(a=\tau\) the sequence just constructed precludes any positive
uniform lower coefficient. It lies in every larger range as well.
Nonnegativity gives \(R(a)=0\) for all \(a\ge\tau\).
\end{proof}

\section{Keeping the height and shortening the rows}\label{sec:growing}

The ratios from a fixed \(m\) form a finite set. Even a sequence of
ratios tending to \(a\) may miss the desired height by many rows. We will instead remove the \emph{same
symbols} throughout the array, close the gaps in each row and only
then repair columns. The effect of a deletion on a pair depends on
how often the deleted symbol separates the pair. This requires an
estimate on triples in addition to the estimates on pairs above.

\subsection{The list before deletion}

Write \(N=Cd/2\) for the original width, reserving \(n\) for the
final width. Throughout Sections~\ref{sec:growing}--\ref{sec:delete},
let \(m\) be sufficiently large and assume
\begin{equation}\label{eq:scale}
 p\ \text{prime},\qquad p\ge m^{96},\qquad
 B=B(m)<C\le2m^2,\qquad D=(C-m^2)_+ .
\end{equation}
Use either choice of classes in Proposition~\ref{prop:fixed} as
appropriate. Since \(\tau m^2\le B\le m^2\), we have
\(k,N\asymp m^2p\). Write \(L_p=2+\lfloor\log_2 p\rfloor\).
The constants below are absolute unless we specify a dependence.

\begin{lemma}\label{lem:wide}
One outcome \(P\) of the ordering in Section~\ref{sec:orders}
satisfies
\begin{align}
 \frac{I(P)}{N^3}
    &\le \frac{2BD}{3C^2}+O\left(\frac{m^7 L_p^3}{\sqrt p}\right),
                 \label{eq:wide}\\
 \#\{i:P_i(X)\in J'\}
    &\le \frac{k}{N}\left(1+O\left(\frac{m^3}{\sqrt p}\right)\right)
                  |J'|+O(m^4) \label{eq:wideint}
\end{align}
for every symbol \(X\) and every interval \(J'\) of positions.
\end{lemma}

\begin{proof}
Here we record the dependence on \(m\) in the earlier argument.
The tents in~\eqref{eq:gram} have height \(J=O(m)\) and slopes
bounded by \(4J^3\). Projection at most doubles either bound in
supremum norm. Since \(\norm h_\infty\le15C\) and \(H_0\) has
slopes bounded by \(16\), the slopes in~\eqref{eq:key} are
\(1+O(m^3/\sqrt p)\), hence in \([1/2,2]\). In particular the
argument of Section~\ref{sec:margin} gives~\eqref{eq:wideint} for
every outcome, using \(B(4+2M_0)=O(m^4)\).

The estimate~\eqref{eq:w} is unchanged. Each key differs from its
raw entry by \(O(m/\sqrt p)\), so the remainder in~\eqref{eq:mid}
is \(O(m^4/p)\) by the slope bound on \(G\).
The convex hull argument depends only on~\eqref{eq:w} and the
multiplicities. In the quadratic term of Lemma~\ref{lem:law},
\(W-t=\epsilon G_e+O(m^2/p)\). Multiplying out gives remainder
\(O(m^3/p^{3/2})\) in~\eqref{eq:product}.

For the discrepancy in Lemma~\ref{lem:disc}, the band in the proof
of~\eqref{eq:model} now has width \(O(m/\sqrt p)\) and the same
order of mean density. On this band \(Z=O(m^4/p)\), so the cost
of the replacement is \(O(m^5/p^{3/2})\). The smooth displacements
have supremum and variation \(O(m^3/\sqrt p)\). Thus
\eqref{eq:mode} costs \(O(m^3L_p^3/p^{3/2})\) and~\eqref{eq:weight}
costs \(O(m^4L_p^2/p^{3/2})\) for the errors in~\eqref{eq:mid}.
Omitting the axes costs \(O(m/p^{3/2})\).
Consequently the mean absolute remainder in~\eqref{eq:pair} is
\(O(m^5L_p^3/p^{3/2})\), since restricting to the actual
slopes costs at most a factor two. Multiplication by \(k/2\) gives the error in~\eqref{eq:wide}.

We need a more careful count than in~\eqref{eq:budget}. For distinct
field indices each of the two image tests in~\eqref{eq:pair} has
exactly \(2D\) extra ordered class pairs. Each extra test adds
\(1/(3d)\). A pair that passes both tests counts twice.
For equal indices and different images the error is \(O(m/\sqrt p)\)
as before. For equal indices and identical images the raw entries
coincide, so the absolute error is at most \(1/3+O(m/\sqrt p)\).
The remainders on this \(2/d\) fraction cost \(O(m^3/\sqrt p)\)
in~\eqref{eq:bill}. Together the two main terms are at most
\begin{equation}\label{eq:fine}
 \frac{Bd}{4}\left(\frac{4D}{3d C^2}
              +\frac{2D}{C^2}\frac{2}{3d}\right)
       =\frac{2BD}{3C^2}.
\end{equation}

For example, the four copied fixed points in Table~\ref{tab:scale}
give eight ordered pairs carrying both tests. Counting sixteen
tests in the first term and eight pairs in the second gives
\(1/25\) in~\eqref{eq:fine}, improving the earlier \(1/10\).

Finally the integer distance range in Section~\ref{sec:orders} is
\(O(NM_0/d)=O(m^4)\). Fluctuations thus cost
\(O(m^4\sqrt k/N)=O(m^3/\sqrt p)\) in normalized score.
Ties cost \(O(kNC^2/N^3)=O(m^2/p)\). Taking one outcome at most
the mean proves~\eqref{eq:wide}.
\end{proof}

\subsection{What deletion measures}

Let \(h_{XY;Z}\) count the rows of \(P\) in which \(Z\) lies
strictly between \(X\) and \(Y\), for three distinct symbols.
The distance is one plus the number of intervening symbols, so
\begin{equation}\label{eq:between}
 e_N(X,Y):=\sum_i|P_i(X)-P_i(Y)|-k(N+1)/3
       =\sum_{Z\ne X,Y}(h_{XY;Z}-k/3).
\end{equation}
Deleting a symbol removes its summand for each surviving pair. A small
sum on the right need not imply that a sample of the summands has a
small sum. We control its fluctuations by the following estimate.

\begin{lemma}[Between counts]\label{lem:energy}
Under~\eqref{eq:scale}, every outcome of the ordering before column
repair satisfies
\begin{equation}\label{eq:energy}
 H_*^2:=\E_{X,Y,Z\ {\rm distinct}}
         \left(\frac{h_{XY;Z}}{k}-\frac13\right)^2
       \ll\frac1{mp}.
\end{equation}
The expectation is uniform on ordered triples.
\end{lemma}

In particular this holds for the \(P\) in Lemma~\ref{lem:wide}.
We first bound the raw comparisons, then count how many can change.

\section{Proof of the between-count estimate}\label{sec:between}

\subsection{A product of two comparisons}

Work on the whole group \(\Gamma=H\times\F_p\). A symbol \((e,x)\)
has label \(U=(z(e),x)\). For \(r=(b,l)\) put
\[
 \phi_r(U)=b\cdot z(e)/m+lx/p\pmod1,\qquad
 S_r(U)=s(\phi_r(U)),\quad
 s(t)=\begin{cases}1-2\{t\}&t\notin\Z,\\0&t\in\Z.\end{cases}
\]
Here \(\{t\}\) is the fractional part, and the formula for \(\phi_r\)
extends by linearity to all of \(\Gamma\).
The elementary identity we use is
\begin{equation}\label{eq:saw}
 s(2w)-s(w+u)-s(w-u)
   =\sgn(s(w))\sgn(f(u)-f(w)),\qquad 2w\notin\Z .
\end{equation}
Indeed, for \(0<w<1/2\) fold \(u\) to \([0,1/2]\).
The left side is \(-1,0,1\) according as \(u<w,\ u=w,\ u>w\),
by splitting at the jump of \(s(w-u)\). Negating \(w\) gives the
other half of the period. For a symbol label \(W\) the field
coordinate is nonzero, so \(2\phi_r(W)\notin\Z\) since \(p>m\)
and \(l\ne0\).

Let \(U,V,W\) be the labels of \(X,Y,Z\). Give the raw between
test value one for strict betweenness, one half for a tie with either
endpoint (including a triple tie), and zero otherwise. Write its row
average as \(b_*(X,Y,Z)\). Then \(1-2b_*\) is the mean of the
product of the two raw comparison signs. The factors
\(\sgn(s(\phi_r(W)))\) cancel by~\eqref{eq:saw}. Thus
\begin{align*}
 1-2b_*=\E_r\,&\big[S_r(2W)-S_r(W+U)-S_r(W-U)\big]\\
              &{}\cdot\big[S_r(2W)-S_r(W+V)-S_r(W-V)\big].
\end{align*}
By simultaneous negation we may average over all
\(b\in L\) and \(l\in\F_p^*\).

Write \(K(A,A')=\E_r S_r(A)S_r(A')\). Uniformly for symbol labels
\(W\) with nonzero field coordinate, \(K(2W,2W)=1/3+O(1/p)\). Indeed the mean of \(s^2\) on a period
is \(1/3\), and the mean on any translated \(p\)-grid with one
point omitted differs by \(O(1/p)\) by bounded variation.
For the other eight terms it suffices to show
\begin{equation}\label{eq:kernel}
 \mathcal M:=\E_{A,A'\in\Gamma} K(A,A')^2\ll1/(mp),
\end{equation}
with uniform independent arguments. To see this, first draw three
symbols independently. Their labels have density bounded by an
absolute constant relative to independent uniform elements of
\(\Gamma\), since each label has at most two preimages and
\(N\asymp|\Gamma|\). For uniform labels the arguments
\((W\pm U,W\pm V)\) are uniform conditional on \(W\).
The pairs \((2W,W\pm U)\) and their analogues also have bounded
density, since doubling has at most four preimages. Restricting to
distinct symbols costs another bounded factor in the upper bound on
a second moment. Squaring the sum of the errors now costs at most a
factor nine. In particular~\eqref{eq:kernel} gives
\(\E(b_*-1/3)^2\ll1/(mp)\).

\subsection{Correlation of two rows}

Interchanging the two averages gives
\[
 \mathcal M=\E_{r,r'}\left(\E_{A\in\Gamma} S_r(A)S_{r'}(A)\right)^2 .
\]
Fix \(r=(b,l)\), \(r'=(c,l')\), and let \(q\) be the additive order
of \(\det(b,c)\) modulo \(m\), with \(q=1\) for zero.
Translating the \(H\)-coordinate by a multiple of \((c_2,-c_1)\)
changes the first phase by \(1/q\) modulo one and fixes the second.
Indeed the subgroup generated by \(\det(b,c)/m\) has order \(q\).
For the other phase use \((-b_2,b_1)\).
Average the first \(q\) multiples of each translation independently,
using
\begin{equation}\label{eq:sawsum}
 \sum_{j=0}^{q-1}s(t+j/q)=s(qt).
\end{equation}
This follows by summing the arithmetic progression on
\(0<t<1/q\) and by cancellation at the jumps.
The row correlation is therefore \(q^{-2}\) times an average
over \(H\) of expressions
\begin{equation}\label{eq:corr}
 F_{x,y}(v)=\frac1p\sum_{j\in\F_p}s(x+j/p)s(y+vj/p),
             \qquad v=l'/l.
\end{equation}
Here \(x,y\) denote the two \(H\)-phases multiplied by \(q\), and
we have reindexed the field coordinate by \(ql\), a unit modulo \(p\).

For each \(x,y\) we have
\begin{equation}\label{eq:l2}
             \sum_{v\in\F_p^*}|F_{x,y}(v)|^2\ll1 .
\end{equation}
In fact let \(g_x(j)=s(x+j/p)\), with normalized additive Fourier
coefficients as in Section~\ref{sec:lines}. Expanding~\eqref{eq:corr}
gives \(\sum_i\widehat g_x(-vi)\widehat g_y(i)\).
The zero-frequency product is at most \(p^{-2}\) by~\eqref{eq:sawsum}.
For \(1\le i<p\) we have \(|\widehat g_x(i)|\ll1/\min(i,p-i)\),
by taking a first difference around the cycle, whose absolute sum
is bounded, and dividing by \(2p\sin(\pi i/p)\).
Thus \(A_i=|\widehat g_x(-i)|,\ B_i=|\widehat g_y(i)|\) have
bounded sums of \(4/3\) powers off zero. H\"older with exponents
\(2,4,4\) applied to \((A_{vi}B_i)^{2/3}A_{vi}^{1/3}B_i^{1/3}\)
gives
\[
  \left(\sum_{i\ne0} A_{vi}B_i\right)^2
     \ll\sum_{i\ne0}A_{vi}^{4/3}B_i^{4/3}.
\]
Summing over \(v\) separates the two sums and proves~\eqref{eq:l2}.

By Jensen's inequality the sum of the squared row correlations
over \(l'\ne0\) is \(O(q^{-4})\) for fixed \(r,c\).
As \(b\) is primitive, \(c\mapsto\det(b,c)\) maps \(H\) onto
\(\Z/m\Z\), with \(m\) preimages per value. There are at most
\(q\) residues of order \(q\). Even allowing all \(c\in H\)
therefore gives a sum bounded by a constant times
\(m\sum_{q\mid m} q^{-3}=O(m)\). Dividing by \(B(p-1)\)
proves~\eqref{eq:kernel}.

\subsection{Comparisons that change when the keys are sorted}

A displacement bound alone would allow too many changes. We also
use the short support of the \emph{difference} of two profiles.
For fixed \(b,X=(e,x),Y=(e',y)\), let \(F_b(X,Y)\) count the
\(l\in T\) for which the raw entries tie or their strict order
fails to agree with the sorted order. We show
\begin{equation}\label{eq:fault}
          \sum_Y F_b(X,Y)^2\ll Np^2/(mp).
\end{equation}

Write \(u=u_{be}(lx)\), \(v=u_{be'}(ly)\) and \(t=F_{e,h}^{-1}(u)\)
for this row. Every counted comparison has
\[
 |u-v|\le|F_{e,h}(t)-F_{e',h}(t)|.
\]
For instance if \(u<v\) and the second key is at most \(t\), then
\(F_{e',h}(t)\ge v\). In \(G_e-G_{e'}\) the common mean removed by
\(\Pi\) cancels. The difference vanishes outside the tents for
\(e,\iota e,e',\iota e'\) and their reflections, at most eight
intervals of length \(1/(2J^2)\). Since \(|u-t|\ll m/\sqrt p\),
we have either
\begin{enumerate}
\item \(|u-v|\ll C/p\), from the \(h\)-term alone, or
\item \(|u-v|\ll m/\sqrt p\) and \(u\) lies within \(O(m^{-2})\)
of one of these eight centers.
\end{enumerate}
Both tests refer only to the raw entries and fixed classes. The
identity
\[
 |f(\alpha)-f(\beta)|
    =\min\{f(\alpha+\beta),f(\alpha-\beta)\}
\]
follows by folding both arguments to \([0,1/2]\).
Thus each test requires a short circular interval condition on
\(l(x\pm y)/p+\theta_{be}\pm\theta_{be'}\) for one of the two signs.

Fix \(e'\) and a sign with \(x\pm y\ne0\). The narrow test counts
\(O(C)\) indices per \(y\). For the second test put
\(j=l(x\pm y)\), \(r=x/(x\pm y)\). Then \(j\) must lie in a set
\(K_0'\subset\F_p\) of size \(O(m\sqrt p)\) and \(rj=lx\)
in a union \(V\) of boundedly many intervals of total size
\(O(p/m^2)\), by the condition on \(u\). These sets do not depend
on \(y\), and \(r\) is injective in \(y\).
For \(U\subset\F_p\) let
\[
 A_U(r,t)=\#\{j\in K_0':rj+t\in U\}.
\]
The count is bounded by \(A_V(r,0)\). To estimate its second moment,
put \(W=\{0,\ldots,\lfloor p/m^2\rfloor\}\) and \(U=V+W\).
The bounded number of intervals gives \(|U|\ll p/m^2\).
For uniform independent \(r,t\in\F_p\), the images of any two
distinct \(j\)'s are independent uniform points. Hence
\[
 \mu=\E A_U=|K_0'||U|/p\ll\sqrt p/m,\qquad
            \E(A_U-\mu)^2\le\mu .
\]
For every \(t\in W\), \(A_V(r,0)\le A_U(r,t)\).
Average the inequality \(A_V(r,0)^2\le2\mu^2+2(A_U(r,t)-\mu)^2\)
over those \(t\), extending only the squared deviations to all \(t\).
This gives
\[
 \sum_r A_V(r,0)^2\le 2p\mu^2+2p^2\mu/|W|
     \ll p(\mu^2+m^2\mu)\ll p^2/m ,
\]
where \(p\ge m^{96}\) suffices. Extending the constant term as
well would lose the saving.

The only zero coefficient is \(x-y=0\), since \(T\) contains
one representative per sign pair. The phase difference is then a
multiple of \(1/m\). For either test its folded value is less than
\(1/m\), so \(b\cdot z(e)=b\cdot z(e')\) modulo \(m\).
For this sign at most \(2m\) classes can contribute, by primitivity
and the two-preimage bound, each for at most \(p\) indices.
Adding the squared bounds for the finitely many tests gives
\[
 \sum_Y F_b(X,Y)^2\ll NC^2+Cp^2/m+mp^2\ll Np^2/(mp),
\]
which proves~\eqref{eq:fault}. By Cauchy--Schwarz over \(b\), the
mean square over \(X,Y\) of the fraction of counted rows is
\(O(1/(mp))\), since \(k=Bd/2\). The difference between
\(h_{XY;Z}/k\) and \(b_*(X,Y,Z)\) is at most the sum of those
fractions for \(X,Z\) and \(Y,Z\). Together with the raw comparison
estimate this proves Lemma~\ref{lem:energy}.

\section{Simultaneous control of score and column counts}\label{sec:delete}

\begin{lemma}[Deleting symbols]\label{lem:delete}
Suppose~\eqref{eq:scale} holds and \(P\) is as in
Lemma~\ref{lem:wide}. Let \(n=N-r\), \(0\le r\le d/2\).
One can delete \(r\) symbols throughout and close the gaps, obtaining
a list \(P'\) of permutations of \(n\) symbols with
\begin{align}
 \frac{I(P')}{n^3}
   &\le\frac{I(P)}{N^3}+O(1/\sqrt m),\label{eq:delete}\\
 \#\{i:P'_i(X)\in J'\}
   &\le \frac{k}{n}\left(1+O\left(\frac{m^3}{\sqrt p}\right)\right)
          |J'|+O(m^4+\sqrt p\,L_p) .\label{eq:deleteint}
\end{align}
The second bound holds for all surviving symbols and all intervals.
\end{lemma}

\begin{proof}
The case \(r=0\) is immediate. Choose a uniform \(r\)-subset \(R\)
of the symbols. Conditional on retaining \(X,Y\), the deleted set
is a uniform sample from the other \(M=N-2\) symbols. Put
\(c_Z=h_{XY;Z}-k/3\). By~\eqref{eq:between},
\[
 e_n(X,Y)=e_N(X,Y)-\sum_{Z\in R}c_Z,\qquad
 \E(e_n(X,Y)\mid X,Y\notin R)=(1-r/M)e_N(X,Y).
\]
The conditional variance is at most \(r M^{-1}\sum c_Z^2\).
Indeed a draw has variance \(v\le M^{-1}\sum c_Z^2\), and the
covariance between two different draws is \(-v/(M-1)\).
Each pair survives with probability \(n(n-1)/(N(N-1))\).
By Cauchy--Schwarz on the fluctuation and then across pairs,
\eqref{eq:energy} gives
\begin{align*}
 \E I(P')&\le\frac{n(n-1)}{N(N-1)}
    \left(I(P)+\binom N2 k\sqrt r\,H_*\right),\\
 \frac{\E I(P')}{n^3}
    &\le\frac Nn\frac{I(P)}{N^3}+O(1/\sqrt m).
\end{align*}
Here \(k\le N\), \(n\asymp N\) and \(r\le p\).
Since \(N/n=1+O(m^{-2})\) and~\eqref{eq:wide} is bounded, the
first term can be replaced by \(I(P)/N^3\) within the stated error.

We also need every row prefix of length \(j\) to lose
\(rj/N+O(\sqrt r\,L_p)\) symbols. For a fixed prefix let \(Z\)
be its loss and \(\theta=j/N\). The probability that any \(s\)
specified draws lie in the prefix is at most \(\theta^s\), by
successive sampling. Expanding the product of the \(r\) factors
\(1+(e^\lambda-1)\ind_{\rm hit}\) gives
\[
    \E e^{\lambda(Z-r\theta)}
       \le (1+\theta(e^\lambda-1))^r e^{-\lambda r\theta}
       \le e^{r\lambda^2}\qquad(0\le\lambda\le1).
\]
Use the complement for the lower tail. For a deviation
\(u=4\sqrt r\,L_p\) take \(\lambda=u/(2r)\) if \(u\le r\),
and otherwise the event is empty. Each tail has probability at most
\(e^{-4L_p^2}\). Since \(k(N+1)\) is polynomial in \(p\), all
prefixes satisfy the bound with probability \(1-O(N^{-2})\).
Conditioning the nonnegative score on this event increases its
upper bound by at most a factor \(1+O(N^{-2})\). Thus some common
deletion satisfies~\eqref{eq:delete} and the prefix condition.

For such a deletion each retained position differs from
\((n/N)P_i(X)\) by at most \(u\), by using the prefix strictly
before \(X\). The inverse image of an interval of length \(|J'|\)
is contained in an interval of at most
\((N/n)(|J'|+2u)+2\) consecutive integer positions. Apply
\eqref{eq:wideint} to get~\eqref{eq:deleteint}.
\end{proof}

Suppose now that \(k/n\to a<1\) and \(L_p=o(m)\). In
\eqref{eq:deleteint} we may fix \(\alpha\) between \(a\) and one.
Take \(w\) to be a large enough \(a\)-dependent multiple of
\(\sqrt p\,L_p\), rounded up to an even integer. As \(m^4\le\sqrt p\),
the additive term is at most \((1-\alpha)w/2\). Also \(\log n=o(w)\)
and \(w/\sqrt n=O_a(L_p/m)=o(1)\).

Apply Lemma~\ref{lem:repair} to the shortened rows.
Combining~\eqref{eq:wide} and~\eqref{eq:delete} gives an actual
Latin rectangle \(Q\) with
\begin{equation}\label{eq:after}
 \frac{I(Q)}{n^3}\le\frac{2BD}{3C^2}
       +O_a\left(\frac{m^7 L_p^3}{\sqrt p}
                  +\frac1{\sqrt m}+\frac{L_p}{m}\right).
\end{equation}
It matters that repair comes last. In the Latin rectangle with rows
\(01423,\ 14230,\ 42301\), removing symbol \(0\) and closing the gaps
makes the first two rows identical, both \(1423\).

\section{The two rounding rules}\label{sec:round}

\begin{proof}[Proof of Theorem~\ref{th:round}]
The cosine inequality in Section~\ref{sec:select} applied to either
height gives the lower bound on taking lower limits. For the upper
bounds fix \(1/2\le a<1\). Choose a product \(M\) of the first few
primes, \(M\ge2\), and put \(\beta=B(M)/M^2\).
We can make \(\beta>\tau\) as close to \(\tau\) as desired
by~\eqref{eq:euler}. With \(M\) fixed, for a large prime \(p\)
choose
\[
 \nu=\left\lfloor\frac{\log p}{96\log M}\right\rfloor,\qquad
 m=M^\nu,\quad B=\beta m^2,\quad C=\lceil B/a\rceil .
\]
Indeed \(B=B(m)\) since the prime support is unchanged. Thus
\(m^{96}\le p<(Mm)^{96}\), and eventually
\begin{equation}\label{eq:growth}
           L_p^{16}\le m,\qquad m^2p\le m^{112}.
\end{equation}
The first follows by logarithmic growth at fixed \(M\), the second
by \(\nu\ge 7\). We have \(B<C\le 2m^2\).

Use \(k=Bd/2\) and \(N=Cd/2\). Now \(0\le N-k/a<d/2\),
so both \(t=\lfloor k/a\rfloor\) and \(s=\lceil k/a\rceil\)
lie between \(N-d/2\) and \(N\). The two ratios \(k/t,k/s\)
tend to \(a\). For \(k>a/(1-a)\) we have \(k<t\), and
\[
          k\le as<k+a,\qquad k-a<at\le k .
\]
These are exactly the floor and ceiling conditions in~\eqref{eq:two}.
Starting from the same \(P\), apply Lemma~\ref{lem:delete} and the
repair separately at \(t\) and \(s\). The deletion sets may differ.

For these widths we only need an error of \(O_a(L_p/\sqrt m)\)
in~\eqref{eq:after}. Indeed, \eqref{eq:scale} and~\eqref{eq:growth}
give \(m^7L_p^3/\sqrt p\le m^{7+3/16-48}\) and \(L_p/m\le m^{-15/16}\).
Use \(B/C\le a\) and
\(D\le m^2(\beta/a-1)_++1\) to get
\begin{equation}\label{eq:charge}
 \frac{2BD}{3C^2}\le
       \frac23\left((\beta-a)_++\frac{a}{m^2}\right).
\end{equation}
For \(D>0\) use \(C\ge m^2\) in the second factor \(D/C\).
Given any tolerance, first approximate \(\tau\) by \(\beta\),
then choose \(p\) sufficiently large for this fixed support.
This gives witnesses of arbitrarily large height with each score
within the tolerance above \(\frac23(\tau-a)_+\). Hence both
lower limits satisfy the claimed upper bound.

\newpage
For \(a=\tau\) the charge is positive for every such finite
support. We choose the support anew as necessary to make both
score bounds \(1/j\) hold at step \(j\). At each step take \(k\) above the preceding larger width,
above \(a/(1-a)\) and at least two. This gives~\eqref{eq:two}
and the two zero limits along the selected sequences.

If \(a>\tau\), fix \(\beta<a\) once and for all. Then \(C\le m^2\),
so \(D=0\). The same selection works, and by~\eqref{eq:growth}
each of the two widths satisfies
\[
       n(L_p/\sqrt m)^{256}
           \le m^{112}m^{16}/m^{128}=1.
\]
This proves~\eqref{eq:power} with one constant throughout. We have
made no attempt to optimize the exponents \(96\) and \(256\).
\end{proof}

\section{Concluding remarks}

At proportion \(3/4\) the earlier ranking forces at least cubic
imbalance. Changing the ranks and repairing columns gives subcubic
imbalance at the same dimensions. To reach a prescribed proportion,
changing even one row can cost cubic order. The estimate on triples
lets us keep the row count and adjust the number of symbols instead.

At \(\lfloor\tau n\rfloor\) the lower bound \(n^2/96\) for
\(n\ge24\) from~\cite[Proposition 3]{PL036} is compatible with
the zero lower limit after division by \(n^3\). We obtain no power
saving at equality. The construction settles neither convergence
over all widths nor perfect balance.

\section*{Verification}

For the Lean proof, open \path{problems/039-latin-rectangle-cutoff/} in the source archive.
\def\releaseurl{https://github.com/troytsv/project-lemma/releases/tag/latin-rectangle-cutoff-v1.0.0}
\par\smallskip\noindent{\small\hfill\ttfamily\href{\releaseurl}{\releaseurl}\hfill\null\par}
\smallskip
\begingroup
\raggedright
\setlength{\parindent}{1.2em}
\noindent
See \path{Statement.lean} for the statements and
\path{formal/README.md} for the replay instructions.
The files below are in \path{formal/}. The proof uses Lean 4.36.0
and Mathlib revision \texttt{fc4f59e577fe} (see \path{lake-manifest.json}).
The proofs of the listed statements use only the standard axioms
\path{propext}, \path{Classical.choice} and \path{Quot.sound}. In \path{LatinSpec.lean} a
row maps each symbol to its position. The positions of any one
symbol are distinct across rows. The sum in~\eqref{eq:score} counts
each unordered pair once.

\paragraph{The uniform threshold.}
In \path{JointResult.lean}, \path{uniform_order_iff} and
\path{lower_threshold} give the two equivalences in
Theorem~\ref{th:cutoff}. Below \(\tau\), \(k\le an\) already implies
\(k\le n\). At and above \(\tau\), \path{no_uniform} in
\path{Selection.lean}, applied to \path{estimate14}, supplies
counterexamples even with \(k<n\) and \(k<an\).
In \path{JointResult.lean}, \path{diagonal} gives the sequence
approaching \(\tau\) from below, and \path{equation15} and
\path{zero_from_cutoff} give~\eqref{eq:range}.

\newpage
\paragraph{Prescribed heights.}
For Theorem~\ref{th:round}, start with \path{finite_lower} in
\path{FirstRow.lean} for \(k\ge1\), \(n\ge2\). Divide by \(n^3\)
and take minima. Since \(k/n\to a\) for either rounding, each
lower limit is at least \((\tau-a)/12\), and also at least zero.
See \path{bounds} and \path{vanishing} in \path{LatinRoundRay.lean}
for the upper bounds and the zero lower limits.

The theorem \path{subsequence} in \path{LatinRoundLimits.lean}
gives the two widths at a common height and, for \(a>\tau\), the
power estimate~\eqref{eq:power}. The result for minima is
\path{minimum_subsequence} in \path{LatinRoundMinimum.lean}.

\paragraph{The error after deletion.}
In \path{LatinEnergyPack.lean}, \path{without_levels} proves
\(mpH_*^2\le 2^{40}\) in~\eqref{eq:energy}. To see the normalization,
\path{energy_moment} in \path{LatinGrowthMoment.lean} gives
\[
 H_*^2=\frac{1}{9k^2\binom N2(N-2)}
         \sum_{X<Y}\ \sum_{Z\notin\{X,Y\}}(3h_{XY;Z}-k)^2 .
\]
Counting both orders doubles the numerator and denominator
(see \path{distinct_eq_twice} in \path{LatinEnergyIdentity.lean}).

On the same permutations, \path{LatinRoundProducer.lean} relaxes
the bound to \(mpH_*^2\le 2^{40}L_p^2\). Thus for \(r\le p\) deletions,
\(\sqrt r\,H_*\le 2^{20}L_p/\sqrt m\) (\path{LatinGrowthTail.lean}).
For the selected widths \path{all_terms} in \path{LatinGrowthScale.lean}
bounds the combined error by \(O_a(L_p/\sqrt m)\), which suffices
in place of the three separate errors in~\eqref{eq:after}.

\paragraph{Rational proportions and fixed classes.}
For Theorem~\ref{th:ray}, \path{fixed_ray} in \path{JointRays.lean}
chooses arbitrarily large moduli. To handle \emph{every} admissible
fixed pair \(m,C\), apply \path{widths} in \path{LatinRationalRay.lean}
with \path{ordered_subsets} from \path{JointRays.lean}. The threshold
on the prime may depend on this pair and the tolerance.

For Proposition~\ref{prop:fixed}, \path{subset_score} in
\path{LatinRationalClasses.lean} treats each allowed subset.
For extra copies use \path{via_ordered} in \path{RateExact.lean}
with \path{ordered_copies} from \path{JointResult.lean}.
These bounds for witnesses also bound the minimum.

\paragraph{Earlier results.}
The companion includes and rebuilds the proofs of the estimates
used here from the public preprint~\cite{PL036}. In particular,
\path{Broad.lean} gives the cubic upper bound and
\path{WindowBounds.lean} specializes it to \(q=4\).
The proof uses the formalization of Hall's theorem by Alena Gusakov,
Bhavik Mehta and Kyle Miller in Mathlib. The historical comparison
with~\cite{AHtorus} and the numerical examples are separate calculations.
\par\endgroup

\paragraph{Contributions.}
Troy Valiyaparampil directed the research and set the verification standards.
OpenAI Codex developed the proofs, wrote the Lean formalization and
checking programs, ran the checks and drafted the paper.
Gemini Neon reviewed the mathematics and presentation of an earlier version.

\newpage
\raggedright
\PLreferences
\bibliographystyle{plain}
\bibliography{references}
\end{document}